\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\title{Stable inversion of coherent two-level survival on a finite frequency band}
\author{Lin Tao}
\hypersetup{pdftitle={Stable inversion of coherent two-level survival on a finite frequency band},pdfauthor={Lin Tao}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We consider the exact complex survival amplitude of a homogeneous two-level Hermitian transport block with squared coupling $q\geq0$ and detuning $D=a\omega+z/(2\omega)$, where $a>0$ and the propagation length are known. On any fixed positive frequency interval of nonzero length and compact real parameter prior, we prove a two-sided uniform estimate in the weighted quotient distance $|q-q'|+\min(q,q')|z-z'|$. A single finite predetermined sufficiently dense frequency menu retains this estimate, including arbitrarily small positive coupling and the exact absence of detuning information at zero coupling. The proof uses the entire dependence of the survival on $q,D$, exact pair-averaged secants and two uniformly separated asymptotic coefficients. It is a stability theorem for calibrated coherent amplitude, not for phase-averaged observations or unknown media.
\end{abstract}

\section{Model and exact observable}
Two-state coherent propagation is a standard reduction of photon mixing in a homogeneous transverse field. Raffelt and Stodolsky~\cite[Sec.~III, Eqs.~(14)--(16)]{RS} diagonalize the mixing block and distinguish the relative phase and amplitude changes in their weak-mixing analysis. Here the transport law is stipulated as exact, and our question is a quantitative inverse one: whether the entire calibrated complex survival determines both real parameters uniformly, even as the mixing amplitude vanishes. We do not derive an astrophysical or instrumental validity domain.

Fix $a,L>0$, $Q<\infty$, a compact interval $J\subset\R$, and $I=[\omega_-,\omega_+]$ with $0<\omega_-<\omega_+<\infty$. For $q\in[0,Q]$, $z\in J$ define
\begin{equation}
 D=a\omega+\frac{z}{2\omega},\qquad
 H=\begin{pmatrix}0&\sqrt q\\\sqrt q&-D\end{pmatrix},
 \qquad A(\omega;q,z)=[e^{-\ii LH}]_{11}.
 \label{eq:model}
\end{equation}
In a homogeneous photon--axion-like-particle (ALP) reduction, $q$ is the squared calibrated off-diagonal coupling, and $z$ represents the mass-squared detuning after known plasma calibration. We assume the uncoupled perpendicular photon and the common active reference phase are known. In the stated survival-only incident preparation there is no incident ALP population or coherence. In the photon block, with the known phase stripped, the perpendicular coefficient is a known nonzero complex $B_\perp$. For the convention $U+\ii V=2\rho_{12}$, where $\rho$ is the incident photon coherency matrix, the exact outgoing cross coherence is $A\overline{B_\perp}\rho_{12}^{\rm in}$ because active and perpendicular components have no mutual conversion. Thus
\begin{equation}
 A=\frac{(U+\ii V)_{\rm out}}{\overline{B_\perp}(U+\ii V)_{\rm in}}.
 \label{eq:stokes}
\end{equation}
This requires calibrated nonzero incident cross coherence and reference, and unnormalized Stokes data (or known intensity enabling their reconstruction). The opposite $V$ convention exchanges the conjugate readout. The theorem below is in calibrated amplitude norm; raw-norm equivalence would additionally require uniformly lower-bounded calibration magnitude. At $A=0$ the readout is still defined. The exact complex observable differs from $|A|^2$ and from a phase average. For example, Payez, Cudell and Hutsem\'ekers~\cite{PCH} analyze how finite wave packets modify the circular polarization relative to plane-wave mixing. Such averaging is outside the present model.

\section{Uniform inverse theorem}
Write $\mathcal D(q,z;q',z')=|q-q'|+\min(q,q')|z-z'|$.
\begin{theorem}\label{thm:main}
There exist constants $0<c\leq C<\infty$, depending only on the fixed calibrated model and compact prior, such that
\begin{equation}
 c\mathcal D(q,z;q',z')\leq
 \|A(\cdot;q,z)-A(\cdot;q',z')\|_{C(I)}
 \leq C\mathcal D(q,z;q',z') .
 \label{eq:main}
\end{equation}
Moreover, there is a finite set $\{\omega_j\}\subset I$, chosen once independently of the unknown parameters and of their separation, for which \eqref{eq:main} holds with the supremum replaced by the maximum at the tags, possibly with a smaller positive $c$. Exact aliases consist only of identical positive-coupling parameters and the full $q=0$ family.
\end{theorem}
In particular, the detuning degeneracy is not an artifact of integration over frequency. At zero coupling all $z$ have identical data, whereas the inverse conditioning on positive coupling has precisely the factor $q$ in the detuning direction.

\subsection{An entire amplitude and a regular boundary coordinate}
Since $(H+DI/2)^2=(D^2/4+q)I$, the exact exponential is
\begin{equation}
 A=e^{\ii LD/2}\left(\cos\frac{L\Omega}{2}
       -\ii D\frac{\sin(L\Omega/2)}{\Omega}\right),
 \qquad \Omega^2=D^2+4q.
 \label{eq:A}
\end{equation}
Both bracketed series are entire in $\Omega^2$, including $\Omega=0$ by continuation. Therefore $A$ is entire in the independent variables $q,D$ (not merely in $\sqrt q$), and $A(0,D)=1$ for all complex $D$, by the power series on the $q=0$ line. Define
\begin{equation}
 F(q,D)=\frac{A(q,D)-1}{q}=\int_0^1 A_q(uq,D)\,\dd u,
 \label{eq:F}
\end{equation}
where the quotient at zero is removable and the derivative inside the integral is with respect to the first argument. This makes $F$ entire. Denote by $A(\omega;q,z)$ and $F(\omega;q,z)$ the composition with $D$ in \eqref{eq:model}. They are holomorphic in $\omega\in\C\setminus\{0\}$ and smooth jointly in their real parameter and frequency variables. In particular there is no loss of smoothness at a resonance $D=0$.

\begin{lemma}\label{lem:asym}
For real $\omega\to+\infty$, uniformly on the entire compact prior, the two derivatives satisfy
\begin{align}
 A_q(\omega;q,z)&=-\frac{\ii L}{a\omega}+O(\omega^{-2}),\label{eq:Aq}\\
 F_z(\omega;q,z)&=\frac{\ii L}{2a^2\omega^3}(1+e^{\ii La\omega})+O(\omega^{-4}).\label{eq:Fz}
\end{align}
In particular the second leading term is nonvanishing along the sequence $\omega_n=2\pi n/(La)$.
\end{lemma}
\begin{proof}
For large real $\omega$, $D>0$ uniformly. Put $h=D^{-1}$, $T=(1+4qh^2)^{1/2}$, $b=2/(1+T)$ and $c_0=2/[T(1+T)]$. Rationalizing the eigenvalue $\lambda=(-D+\Omega)/2$ and the complementary spectral weight $r=(1-D/\Omega)/2$ yields $\lambda=qhb$, $r=qh^2c_0$. The exact amplitude is
\[
 A=(1-r)e^{-\ii L\lambda}+r e^{\ii L(D+\lambda)}.
\]
It follows that the regularized function in \eqref{eq:F} is exactly
\begin{equation}
\begin{split}
 F={}&-\ii Lhb\int_0^1 e^{-\ii L u qhb}\,\dd u\\
 &+h^2c_0\left(e^{\ii LD+\ii Lqhb}-e^{-\ii Lqhb}\right).
\end{split}
\label{eq:rat}
\end{equation}
This holds also at $q=0$; no inverse power of small $q$ occurs. Analyticity of $b,c_0$ near the compact strip $[0,Q]\times\{0\}$ gives $b,c_0=1+O(h^2)$, $\partial_h b,\partial_h c_0=O(h)$, and $\partial_q b,\partial_q c_0=O(h^2)$, uniformly. As $|e^{\ii LD}|=1$, the integral term is $-\ii Lh+O(h^2)$ with $q$ derivative $O(h^2)$, and the second term is $O(h^2)$ with $q$ derivative $O(h^3)$. Thus $A_q=F+qF_q=-\ii Lh+O(h^2)$.

At fixed $q$, differentiate the exact \eqref{eq:rat}, using $\partial_D h=-h^2$. Differentiating its integral term gives $\ii Lh^2+O(h^3)$; differentiating the second gives $\ii Lh^2 e^{\ii LD}+O(h^3)$, because the derivative of $h^2c_0$ costs $O(h^3)$, and derivatives of the slow exponents $\pm\ii Lqhb$ are $O(h^2)$. This proves
\[
 \partial_D F=\ii L D^{-2}(1+e^{\ii LD})+O(D^{-3}).
\]
Now $\partial_z D=1/(2\omega)$, $h=(a\omega)^{-1}+O(\omega^{-3})$ and $e^{\ii LD}=e^{\ii La\omega}(1+O(\omega^{-1}))$, uniformly. These substitutions give \eqref{eq:Aq}--\eqref{eq:Fz}. The sign of the fast term is positive; the sequence in the lemma therefore has limit $\omega_n^3F_z=\ii L/a^2+o(1)$, uniformly.
\end{proof}
At $q=0$ one can directly check from \eqref{eq:rat} that $F(0,D)=-\ii L/D+(e^{\ii LD}-1)/D^2$, removable at $D=0$ with value $-L^2/2$. The derivatives used above are derived from exact expressions, not by differentiating uncontrolled remainder symbols. Large mathematical $\omega$ is used solely to separate analytic functions, not to extend the physical validity of the transport model.

\subsection{Exact normalized secants and finite sampling}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
By symmetry suppose $q\geq q'$. Define functions on $I$ by
\begin{align*}
 B(\omega)&=\int_0^1 A_q(\omega;q'+u(q-q'),z)\,\dd u,\\
 C_1(\omega)&=\int_0^1 F_z(\omega;q',z'+u(z-z'))\,\dd u.
\end{align*}
The dependence on the pair parameters is implicit in $B,C_1$. They are defined even when either interval of integration degenerates or $q'=0$. Exact telescoping, first at fixed $z$ in $q$ and then at fixed $q'$ in $z$, gives
\begin{equation}
 A(q,z)-A(q',z')=(q-q')B+q'(z-z')C_1.
 \label{eq:secant}
\end{equation}
In \eqref{eq:secant} data are functions of $\omega$. Both averages are holomorphic on $\C\setminus\{0\}$: the entire expressions and compact integration variable give local uniform derivative bounds there. On the real band the family and its $\omega$ derivatives vary continuously in all pair parameters.

For \emph{every} fixed pair of parameters the functions $B,C_1$ are linearly independent, even over $\C$. If $\alpha B+\beta C_1=0$ on $I$, the identity theorem extends it to all positive real $\omega$. Averaging Lemma~\ref{lem:asym} gives $B=-\ii L/(a\omega)+O(\omega^{-2})$ and $C_1=\ii L(1+e^{\ii La\omega})/(2a^2\omega^3)+O(\omega^{-4})$. Multiplying the zero identity by $\omega$ and passing to infinity gives $\alpha=0$. Multiplying by $\omega_n^3$ along the sequence in Lemma~\ref{lem:asym} then gives $\beta=0$. This argument includes coincident parameter pairs and the divided boundary at zero coupling.

Take the family of $\alpha B+\beta C_1$ over the full compact pair prior, allowing all real $\alpha,\beta$ with $|\alpha|+|\beta|=1$. It is a compact subset of $C(I;\C)$, by joint uniform continuity. It contains no zero function by the preceding independence, so the minimum of its supremum norm is some $m>0$. Its supremum norm is bounded above by some $M<\infty$. If $d=q-q'+q'|z-z'|>0$, the normalized difference in \eqref{eq:secant} belongs to the family, taking
\[
 \alpha=(q-q')/d,\qquad \beta=q'(z-z')/d .
\]
Hence $md\leq\|A-A'\|_{C(I)}\leq Md$. If $d=0$, \eqref{eq:secant} is exactly zero. Swapping the two worlds proves \eqref{eq:main}. The independence argument at coincident pair parameters also gives the true differential rank two for $q>0$ and the exact lost $z$ direction at $q=0$. But differential rank alone would not establish uniform secant control.

For finite sampling the normalized family has a common Lipschitz constant $K<\infty$ in $\omega$, by compactness and continuity of the $\omega$ derivatives in \eqref{eq:A}--\eqref{eq:F}. Fix a partition of $I$ including endpoints with maximal spacing at most $m/[2(K+1)]$. For any function in the normalized family, choose a point of maximum modulus and a sampled tag within this spacing. The sampled modulus is at least $m-Km/[2(K+1)]\geq m/2$. Thus \eqref{eq:secant} proves the same two-sided estimate with the finite maximum and lower constant $m/2$. The partition does not depend on either unknown world or the coupling's distance to zero. This also proves the exact aliases asserted in the theorem.
\end{proof}

\section{Discussion and limitations}
The uniform parameter loss follows from the exact analytic survival, including the fast oscillatory branch in \eqref{eq:rat}. If calibrated samples are known within an error $\varepsilon$ in complex amplitude, any two compatible models have $|q-q'|\lesssim\varepsilon$ and $\min(q,q')|z-z'|\lesssim\varepsilon$; on a fixed $q\geq q_{\min}>0$ this gives detuning error $O(\varepsilon/q_{\min})$. No such detuning bound is possible at $q=0$. These are consequences of the deterministic modulus in the stated prior, not detector sensitivity estimates. The nondegenerate positive band and the known dispersion coefficient $a>0$ matter for the analytic separation. We have not optimized the tag number or shown that every sparse menu works.

Equation~\eqref{eq:A} is the conventional exact homogeneous mixing amplitude expressed relative to a calibrated photon reference; no novelty is claimed for the forward diagonalization or for the appearance of polarization effects from mixing. The contribution is the uniform weighted inverse bound, including all pair coalescences and the degenerate face, and the fixed finite design. The model excludes signed-coupling recovery, uncertain incoming coherencies, variable background, attenuation, unknown dispersion, phase averaging and device or cosmological inference. The finite menu is a mathematical consequence of holomorphic identification and compact normalized secants, not a prescription for an experiment requiring arbitrarily large frequencies.

\section*{Reproducibility and disclosure}
The accompanying short symbolic Python diagnostic checks the trace-shift square, the rationalized series with the total $D$ derivative, and the removable $q=0$ coefficient. It is a supplementary exact algebra check; the uniform continuum proof is contained in the manuscript. ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. Contact: \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.

\end{document}